\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Integer and Liouville Volumes Along a Fixed Divisor Progression},
 pdfauthor={Sayed Barez},
 pdfsubject={Volumes of Cartier divisors, Diophantine representation and transcendence}}
\newtheorem{thm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\1}{\mathbf 1}
\newcommand{\Rho}{\mathcal R}
\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\Proj}{Proj}
\title{Integer and Liouville Volumes\\[2pt]Along a Fixed Divisor Progression}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For every computably enumerable set $S$ of positive integers we construct a smooth projective variety $X$ rational over $\mathbb Q$ and two integral Cartier divisors $A,B$ over $\mathbb Q$. Every divisor $NA+B$ with $N\ge1$ is big. Its volume is a positive integer for $N\notin S$ and a Liouville number for $N\in S$. The integer values agree with a single polynomial in $\mathbb Z[N]$. For one computably enumerable complete set the Liouville values are algebraically independent, and every nonconstant rational function over $\mathbb Q$ in finitely many of them is Liouville. The construction uses a rational elliptic surface to sample integer tuples, two Pell equations to control rational approximations, and a toric bundle to realize the resulting expression by a complete linear series.
\end{abstract}

\section{Introduction}

For an integral Cartier divisor $D$ on a smooth projective $d$-fold
$X$ over $\Q$, its volume is
\[
                 \vol_X(D)=\limsup_{m\to\infty}
                 \frac{d!}{m^d}\dim_\Q H^0(X,\OO_X(mD)).
\]
The arithmetic of this number can be complicated even when the
variety and the divisor are defined over the rationals. We ask how
much of that arithmetic can vary along an integral affine line on
one fixed variety.

A set of positive integers is \emph{computably enumerable} if some
algorithm lists its elements. A \emph{Liouville number} is an
irrational real $\alpha$ such that for every positive integer $k$
there are rational approximations $a/b$ with arbitrarily large
$b$ satisfying $0<|\alpha-a/b|<b^{-k}$. Liouville's theorem
implies transcendence.

\begin{thm}\label{th:main}
For every computably enumerable $S\subseteq\Z_{>0}$ there exist a
smooth projective $\Q$-rational variety $X$, two integral Cartier
divisors $A,B$ over $\Q$, and a polynomial $P\in\Z[N]$ such that
$NA+B$ is big for every $N\ge1$ and, writing $v_N=\vol_X(NA+B)$,
\begin{equation}\label{eq:main}
 \begin{aligned}
     N\notin S&\quad\Longrightarrow\quad v_N=P(N)\in\Z_{>0},\\
     N\in S&\quad\Longrightarrow\quad v_N>P(N)
                        \quad\text{and }v_N\text{ is Liouville}.
 \end{aligned}
\end{equation}
One has $P(N)>0$ for all $N\ge1$.
\end{thm}

The variety and the two divisors may depend on $S$. The only
quantity varied after their construction is the integer $N$.
For sets indexed from zero apply the theorem to $S+1$ and replace
$B$ by $A+B$.

\begin{thm}\label{th:ind}
For one computably enumerable complete set $S$, the data in
Theorem~\ref{th:main} can be chosen so that $(v_N)_{N\in S}$ is
algebraically independent over $\Q$. Every nonconstant rational
function over $\Q$ in finitely many distinct members of this
family takes a Liouville value.
\end{thm}

\begin{cor}\label{cor:decision}
There are fixed $X,A,B$ for which the sets of positive integers
$N$ such that $v_N$ is integral, rational or algebraic coincide
and are co-computably enumerable complete under many-one reductions.
Nevertheless $v_N$ is computable uniformly in $N$ to any prescribed
absolute precision.
\end{cor}

K\"uronya, Lozovanu and Maclean \cite[\S3]{klm} obtained a
transcendental volume function on a fourfold. Borntr\"ager and
Nickel \cite[\S4]{bn} realized $\pi$ as a divisor volume using a
projective bundle over a product of elliptic curves. Our concern is
the arithmetic type of each individual value in a progression.
The dimension of our construction depends on the chosen Diophantine
presentation and can be very large.

\subsection*{Plan of the proof}

We construct an affine family $M(p)=A_0+pB_0'$ on a fixed smooth
projective rational variety with
\begin{equation}\label{eq:master}
             \vol(M(p))=R(p)+Q(p)I(p),\qquad 0\le p\le1 ,
\end{equation}
where $R,Q\in\Q[p]$ are strictly positive on the whole interval.
The function $I$ vanishes at $1/N$ for $N\notin S$ and is Liouville
at $1/N$ for $N\in S$. Control of the entire term $R$ is essential.
An unknown common summand might disappear upon subtracting two
volumes while preventing any conclusion about either volume alone.

Section~\ref{sec:surface} produces a piecewise cubic integral whose
fourth derivative samples the lattice at spacing $x$. In
Sections~\ref{sec:pell}--\ref{sec:liouville} we build the test
function. The outer Pell index bounds the integer witnesses in a
Diophantine representation. An inner pair of Pell solutions creates
a multiplicity that makes each infinite inner sum rational.
Gaps between the retained outer indices give the approximations.

Sections~\ref{sec:shifts}--\ref{sec:polytope} convert the signed
integral to a positive one. Averages over full periods remove the
lattice oscillation from the individual moments used in $R$.
A differential identity preserves the original samples in a joint
moment. Finally Sections~\ref{sec:geometry}--\ref{sec:finish}
compute all the sections on a toric bundle and clear the
denominators in the background polynomial.

\section{Lattice sampling on a rational elliptic surface}\label{sec:surface}

\subsection{Sections of the elliptic fibration}

Take a general pencil of plane cubics through eight rational points
with nine distinct transverse base points and geometrically integral
members. Such data exist over $\Q$. A general line in $\PP^9$ misses
the reducible cubics, a closed locus of dimension at most $2+5=7$.
Two general generators meet transversely. Any eight of the nine
intersections impose independent conditions. Indeed, restriction
to a smooth cubic in the pencil leaves a line bundle of degree one
after subtracting the eight points, with one section, and the kernel
of restriction has dimension one. The required properties therefore
hold on a nonempty open set of ordered eight-tuples, which contains
rational points. The ninth base point is rational as well.

Blow up the nine points to obtain a rational surface $T$.
Denote by $F=-K_T$ the fiber class, by $O$ the ninth exceptional
section and by $v$ the difference of the first two exceptional
curves. Then
\[
          O^2=-1,\qquad O\cdot F=1,\qquad F^2=0,\qquad
                      v^2=-2,\qquad v\perp O,F .
\]

\begin{lem}\label{lem:sections}
Every class $C_k=O+kv+k^2F$ for $k\in\Z$ is represented by a
section of the elliptic fibration. Consecutive sections are disjoint.
\end{lem}
\begin{proof}
The class has square $-1$, fiber degree one and Euler characteristic
one by Riemann--Roch. Serre duality gives $h^2=0$ since
$(K_T-C_k)\cdot F=-1$. An effective representative has one horizontal
component of degree one. Its normalization maps isomorphically to
the base, so its image is a section, of square $-1$ by adjunction.
As every fiber is integral, the vertical remainder has class a
nonnegative multiple of $F$. The square forces this multiple to be
zero. Finally $C_k\cdot C_{k+1}=0$. We may compute all section
dimensions after extension to $\C$.
\end{proof}

For $x>0$ and real $y,z$ put
\begin{equation}\label{eq:slope}
 \begin{aligned}
     k&=\lfloor y/x\rfloor,\qquad b=y-kx,\qquad a=x-b,\\
     h&=z-k^2a-(k+1)^2 b .
 \end{aligned}
\end{equation}
Write $r_+=\max(r,0)$. Define $V$ to be zero at $x\le0$ and set
\begin{equation}\label{eq:V}
                  V(x,y,z)=2h_+^2-(h-a)_+^2-(h-b)_+^2
                                   \qquad(x>0).
\end{equation}

\begin{prop}\label{pr:uniform}
The function $V$ is continuous and homogeneous of degree two.
For integral triples in the $m$th dilation of any fixed bounded box,
\begin{equation}\label{eq:surface}
          h^0(T,xO+yv+zF)=\tfrac12 V(x,y,z)+O(m+1)
\end{equation}
uniformly, including where the slopes $k$ are unbounded.
\end{prop}
\begin{proof}
For $x>0$ the divisor is linearly equivalent to $aC_k+bC_{k+1}+hF$.
The divisor $C_k+C_{k+1}+F$ is nef by intersection with its
components and every other irreducible curve. It pairs with our
class to $2h$. Thus $h<0$ rules out effectivity. For $h\ge0$,
negative intersections force at least $(a-h)_+$ copies of $C_k$
and $(b-h)_+$ copies of $C_{k+1}$ in every effective representative.

Put $\alpha=\min(a,h)$ and $\beta=\min(b,h)$. Removing these fixed
components leaves $P=\alpha C_k+\beta C_{k+1}+hF$. We have
\begin{equation}\label{eq:nef}
 P^2=2h(\alpha+\beta)-\alpha^2-\beta^2,\qquad
 h^0(P)=1+\tfrac12(P^2+\alpha+\beta).
\end{equation}
For $h=0$ this is immediate. Otherwise at least one coefficient
is positive. For the first section $C$ added to $hF$, restriction
to a smooth fiber gives a degree-one line bundle whose unique
section up to scale vanishes at its intersection with $C$. Hence
$C$ is fixed and $h^0(C+hF)=h+1$. Riemann--Roch and duality give
$H^1(C+hF)=0$. Add the remaining copies successively. The restriction
after adding the $j$th copy of a section has degree $h-j\ge0$ on
it, since the two sections are disjoint. The restriction sequence
preserves vanishing of $H^1$, proving \eqref{eq:nef}.

Here $P^2=V(x,y,z)$, so the error for $x>0$ is at most $1+x/2$.
For $x<0$ the fiber degree excludes sections. For $x=0$ effectivity
requires a sum of fibers, hence $y=0$ and $z\ge0$, giving $z+1$
sections. The formulas agree across integral slopes, and the bound
$0\le V\le2xz_+$ for $x>0$ gives continuity at $x=0$.
Homogeneity follows from \eqref{eq:slope}.
\end{proof}

\subsection{The fourth derivative}

Fix $0<x\le1/4$ and set $J_x(y)=\int_0^{10} V(x,y,z)\,dz$. Put
\[
             q=k^2a+(k+1)^2b=\frac{y^2+ab}{x},\qquad H=10-q.
\]
For $|y|<3\sqrt{x}$ we have $q\ge0$ and
$q+\max(a,b)\le y^2/x+5x/4<10$. Integrating \eqref{eq:V} gives
\begin{equation}\label{eq:cubic}
              J_x(y)=P_k(y)=\frac{2H^3-(H-a)^3-(H-b)^3}{3}.
\end{equation}
For fixed $k,x$ this is a cubic polynomial in $y$. Direct expansion
gives
\begin{equation}\label{eq:jump}
            P_k-P_{k-1}=4(y-kx)^3,\qquad P_k'''=12(2k+1).
\end{equation}
Indeed, with $b=y-kx$ the previous pair of coefficients is
$-b,x+b$, and the previous value of $H$ is $H+2b$.

\begin{lem}[Sampling]\label{lem:sample}
For $l\ge1$ and any $C^{4l}$ function $f$ supported in
$\{|y_i|\le\sqrt x:1\le i\le l\}$,
\begin{equation}\label{eq:sample}
  \int_{[-1,1]^l\times[0,10]^l}
      \left(\prod_{i=1}^l\partial_{y_i}^4\right) f(y)
        \prod_{i=1}^l V(x,y_i,z_i)\,dy\,dz
                  =24^l\sum_{w\in\Z^l}f(xw).
\end{equation}
\end{lem}
\begin{proof}
The first two derivatives and the value in \eqref{eq:cubic} agree
at each knot. The third derivative jumps by $24$. The distributional
fourth derivative on $|y|<3\sqrt x$ is therefore
$24\sum_k\delta_{kx}$ restricted to this interval. Integrate by parts
in each coordinate successively. For fixed $x$ there are only
finitely many knots meeting the support. We never differentiate in $x$.
\end{proof}

\section{Two Pell equations and bounded witnesses}\label{sec:pell}

\subsection{An infinite set with arbitrarily long gaps}

Put $\lambda=3+\sqrt8$ and write
\[
                  A_n+\sqrt8\,U_n=\lambda^n\qquad(n\ge0).
\]
These are all the solutions of $A^2-8U^2=1$ with $A\ge1$ and
$U\ge0$. Indeed multiplication by a power of $\lambda$ brings a
positive norm-one unit of $\Z[\sqrt8]$ into $[1,\lambda)$, where
only $1$ is possible. For $n\ge2$ let $c_n$ count the signed
integer pairs $a,b$ with
\begin{equation}\label{eq:norm}
                  3(a^2-2b^2)=U_n,\qquad |a|,|b|\le6U_n .
\end{equation}
Define
\[
      d_n=n(A_n-1),\qquad
      \mathcal S=\{n\ge2:c_n>0,\ 7\nmid d_n\}.
\]

\begin{lem}\label{lem:gaps}
The set $\mathcal S$ contains $2^k$ for every $k\ge1$. Its
complement contains arbitrarily long intervals arbitrarily far out.
\end{lem}
\begin{proof}
The doubling identity gives
\[
                  U_{2^k}/3=2^k\prod_{i=1}^{k-1}A_{2^i}.
\]
If an odd prime $p$ divides $A_{2^i}$ with $i\ge1$, work in
$\mathbb F_{p^2}$ with a square root of $8$. Then
$\lambda^{2^{i+1}}=-1$ and the order of $\lambda$ is $2^{i+2}$.
Frobenius sends it to itself or to its inverse. Thus
$p\equiv\pm1\bmod8$ and $2$ is a square modulo $p$.

The ring $\Z[\sqrt2]$ is Euclidean for the absolute norm, by
rounding both coefficients of a quotient to the nearest integers.
Evaluation at a square root of $2$ modulo $p$ gives an ideal of
index $p$, hence an element of absolute norm $p$. Also $\sqrt2$
has absolute norm two and $1+\sqrt2$ changes the sign of a norm.
It follows that $M=U_{2^k}/3$ is a positive norm. By a sign and
a power of $\lambda$ arrange the first embedding in
$[\sqrt M,\lambda\sqrt M)$. The second is then positive and at
most $\sqrt M$, giving the bounds in \eqref{eq:norm}. Modulo
seven choose $\sqrt8=1$. The image of $\lambda$ is four, of
order three. Since $2A_j=\lambda^j+\lambda^{-j}$, this gives
$A_{2^k}\not\equiv1\bmod7$.

For the gaps, note that $U_r\equiv r\bmod8$ for odd $r$ by the
recurrence of trace $34$ on the odd subsequence, starting at $1,35$.
There are arbitrarily large primes $r>3$ congruent to $3$ or $5$
modulo eight. Indeed take a positive integer congruent to $3$
modulo eight and to $1$ at finitely many excluded odd primes.
At least one prime factor lies outside the classes $\pm1$ modulo
eight. For such an $r$, some prime $p\equiv3,5\bmod8$ occurs with
odd exponent in $U_r$, since $U_r$ is odd and not congruent to
$\pm1$.

Modulo $p$ the order of $\lambda^2$ divides $r$ and is nontrivial
since $U_1=1$. Hence it is $r$. Frobenius gives $r\mid p\pm1$,
so $p>r$ since both are odd primes. For $p\nmid h$ the binomial
expansion gives
\[
                U_{rh}/U_r\equiv h A_r^{h-1}\not\equiv0\bmod p.
\]
The prime $p\ne3$ is inert in $\Q(\sqrt2)$, so its exponent in
any nonzero norm from $\Z[\sqrt2]$ is even. Thus $rh\notin\mathcal S$.

For a prescribed $L$ choose $L$ pairs $(r_i,p_i)$ in this way,
each new $r_i$ exceeding all earlier primes. The conditions
$T+i\equiv0\bmod r_i$ and $T+i\equiv1\bmod p_i$ for $1\le i\le L$
admit arbitrarily large positive $T$ by the Chinese remainder
theorem. They exclude every index from $T+1$ through $T+L$.
\end{proof}

\subsection{A finite system of integer tests}

For $j,n>0$ we have
\begin{equation}\label{eq:divisibility}
                         U_n\mid U_j\quad\Longleftrightarrow\quad n\mid j.
\end{equation}
Indeed $U_{kn+r}\equiv A_n^k U_r\bmod U_n$ with $0\le r<n$,
$\gcd(A_n,U_n)=1$ and $0\le U_r<U_n$. Thus one can impose the
outer conditions without including the index $n$ as a variable.
Use $A^2-8U^2=1$, $A\ge17$, $U\ge1$, the constraints in
\eqref{eq:norm} with $U$ in place of $U_n$, and positive remainders
on division of $U$ by $U_7$ and of $A-1$ by seven. Require each
remainder to be smaller than its modulus. The quotients and
remainders are then unique.

Fix the set $S$ of Theorem~\ref{th:main}. For the additional
conclusion of Theorem~\ref{th:ind}, use the specific choice
\begin{equation}\label{eq:complete}
                 S=\{U_{7^e}:e\in K\},
\end{equation}
where $K$ is an infinite computably enumerable complete set of
positive integers. The map $e\mapsto U_{7^e}$ is computable and
strictly increasing, so this $S$ is also complete.

By the Davis--Putnam--Robinson--Matiyasevich theorem
\cite[Theorem~8.1]{poonen}, choose a fixed polynomial equation
with integer input $W$ and integer witnesses representing $W\in S$.
Introducing a variable for each intermediate sum and product
reduces the list to integral equations of degree at most two.
Impose $W\ge1$ and bound $W$, every witness and every intermediate
value in absolute value by $U$. At $W=N$ and $U=U_n$ let $b_n(N)$
be $c_n$ times the number of these bounded tuples if $n\in\mathcal S$,
and zero otherwise. Then for a fixed $C$,
\begin{equation}\label{eq:counts}
 \begin{gathered}
  0\le b_n(N)\le e^{Cn},\qquad N\notin S\ \Longrightarrow\ b_n(N)=0,\\
  N\in S\ \Longrightarrow\ b_n(N)\ge1
                       \text{ for all sufficiently large }n\in\mathcal S .
 \end{gathered}
\end{equation}
The bound follows by counting in boxes and using $U_n<6^n$.
For the last assertion fix just one finite witness. Every entry
eventually fits. The representation may have infinitely many
witnesses for a given input. All the Diophantine quantifiers
in this step range over integers, even though the final variety
will be defined over $\Q$.

\subsection{Producing the exact inner multiplicity}

At $A=A_n$ and $U=U_n$ impose the additional integer conditions
\begin{equation}\label{eq:inner}
      X^2-8Z^2=1,\qquad Z=UY,\qquad Y=(A-1)J,\qquad
                        X>1,\quad Z,Y,J\ge0 .
\end{equation}
Include a primed copy with $1\le X'<X$ in place of $X>1$,
allowing index zero. In the construction for \eqref{eq:complete}
also require $N\mid Z,Z'$ with nonnegative quotients. For a
contributing $N$ put $r_N=7^e$ if $N=U_{7^e}$ in this latter
construction. In the general construction omit the extra
divisibilities and set $r_N=1$.

\begin{lem}\label{lem:multiplicity}
For a fixed outer tuple and contributing input the possible values
of $X+\sqrt8 Z$ are
\begin{equation}\label{eq:scales}
                  \lambda^{m r_N d_n},\qquad m=1,2,\ldots .
\end{equation}
For each $m$ there are exactly $m$ choices of the primed tuple.
All integer coordinates, including the quotients, have absolute
value at most $X$.
\end{lem}
\begin{proof}
By \eqref{eq:divisibility}, $U_n\mid Z$ selects the indices $kn$.
The sequence $U_{kn}/U_n$ in $k$ has trace $2A_n$ and initial
values $0,1$. Modulo $A_n-1$ the recurrence gives
$U_{kn}/U_n\equiv k$. Thus the positive indices are the multiples
of $d_n=n(A_n-1)$. For \eqref{eq:complete} the extra divisibilities
require both indices to be multiples of $7^e$. Since $7\nmid d_n$,
the step is exactly $r_N d_n$. The primed index runs from zero
through $(m-1)r_Nd_n$ in these steps, and all quotients are unique.

The outer variables are bounded using
$X\ge A_{2n}=2A_n^2-1>6U_n$. The inner coordinates are bounded
by $X$ using $Z<X$, $Z'<X'<X$ and the nonnegative divisions.
\end{proof}

The cutoff on the Diophantine witnesses depends on $n$ alone.
This keeps the multiplicity $b_n(N)$ independent of $m$, which
will let us sum \eqref{eq:scales} exactly.

\section{Polynomial tests at a moving lattice}\label{sec:tests}

Collect the variables just described in $w\in\Z^l$, including $W$
and, in the second construction, two quotients $T,T'$. The
coordinates $X,Y,Z,J$ of \eqref{eq:inner} are integers in the
following calculations. We use a real parameter $0\le p\le1$ to
impose
\begin{equation}\label{eq:parameter}
                     pW=1,\qquad pZ=T,\qquad pZ'=T',
\end{equation}
omitting the last two conditions in the general construction.
Write the remaining finite list of tests as $Q(w)\ge0$ for
$Q\in\mathcal Q$, integral polynomials of degree at most two.
Use both signs for an equality and replace strict integer
inequalities by weak ones. Fix $D=100(l+2)$.

For rational $\alpha<\beta$ choose distinct rational nodes
$s_0,\ldots,s_D$ in $[\alpha,\beta]$. For $z>0$ define
\begin{equation}\label{eq:cutoff}
       C_{\alpha,\beta}(u,z)
       =\sum_{j=0}^D \frac{(u-s_j z)_+^D}
                             {\prod_{h\ne j}(s_h-s_j)} .
\end{equation}
It vanishes for $u\le\alpha z$ and equals $z^D$ for $u\ge\beta z$,
by the leading coefficient in Lagrange interpolation of $(u-sz)^D$
in $s$. At $u\ge\beta z$ the two occurrences of $(-1)^D$ cancel.
For the interval $[-1,-1/2]$ use negatives of rational squares
as nodes. All these expressions are $C^{D-1}$ in their arguments.

Take $0<x\le1/4$ and $-1\le y_i\le1$. Define
\begin{equation}\label{eq:indicator}
   F(x,y)=\prod_{Q\in\mathcal Q} C_{-1,0}\bigl(x^2 Q(y/x),x^2\bigr)
             \prod_{i=1}^l C_{-1,-1/2}(-y_i^2,x).
\end{equation}
All arguments $x^2 Q(y/x)$ extend polynomially to $x=0$.
At $y=xw$ the first product tests the integer inequalities
exactly. The second product requires $y_i^2<x$ for all $i$ and
equals $x^{Dl}$ when $y_i^2\le x/2$ for all $i$.

Introduce variables $-2\le u\le3$, $0\le\tau\le1$ and define
\[
    \Phi_p=(\tau+u-p)_+^D(\tau-u+p)_+^D,\qquad
    L_p=\Phi_p(x^2-16\tau)_+^D C_{1,2}(u,x).
\]
On its nonzero set $L_p$ requires $u>x$ and
$|u-p|<\tau<x^2/16$. The only occurrence of $p$ is in $\Phi_p$.
Let $\mathcal E$ consist of the expression $u y_W-x$ and, when
the extra divisibilities are used, also $u y_Z-y_T$ and
$u y_{Z'}-y_{T'}$. Here subscripts name coordinates of $w$.
Put
\[
                G=\prod_{E\in\mathcal E}
                    C_{-2,-1}(16E,x^2)C_{-2,-1}(-16E,x^2).
\]
At $p=1/N$ the nonzero set of $L_p$ has $p>x-x^2/16$.
At a lattice point $y=xw$ each nonzero error with $p$ substituted
for $u$ has absolute value at least $px$. Substituting $u$ back
changes each error by less than $x^2/16$ since $|y_i|\le1$.
A failed equation therefore has $|E|\ge px-x^2/16> x^2/8$,
so one of the two factors vanishes. A correct equation gives
$16|E|<x^2$, hence both upper plateaus.

Finally let $0\le t\le1/4$, $0\le v\le2$ and define
\begin{align}
 \phi(x,y,t,v,u,\tau;p)&=F(x,y)L_pG\,(t^2-4x)_+^D
                (1+t^2-v)_+^D(vx-2t y_X)_+^D,\label{eq:test}\\
 I(p)&=\int x^{3l}\sum_{w\in\Z^l}
         \phi(x,xw,t,v,u,\tau;p)\,dx\,dt\,dv\,du\,d\tau .
                                                        \label{eq:signal}
\end{align}
The sum uses the zero extension in $y$ outside the box, valid since
the support is in $|y_i|\le\sqrt x$. There are $O(x^{-l/2})$
eligible samples, so the bounded factors and $x^{3l}$ give absolute
convergence. The integral is continuous in $p$ by domination.

\section{Rational sums and Liouville approximation}\label{sec:liouville}

\subsection{The integral for one integer tuple}

At any nonzero sample in \eqref{eq:signal} with $p=1/N$ we have
a solution of the integer system. Write $H=X+\sqrt{X^2-1}$.
The last three factors of \eqref{eq:test} imply
\begin{equation}\label{eq:small}
       2tX<v<1+t^2,\qquad 0<t<H^{-1},\qquad 0<x<t^2/4 .
\end{equation}
Indeed the roots of $1+t^2-2Xt$ are $H^{-1}$ and $H$, and
$H^{-1}<1/4$ by \eqref{eq:scales}. Conversely fix a solution and
take parameters satisfying \eqref{eq:small}. By
Lemma~\ref{lem:multiplicity}, $xw_i^2\le xX^2<1/4$. Thus the
support factors of \eqref{eq:indicator} all have their upper
plateau values. Also $N=W\le X$, so $p\ge1/X$ and
$u\ge p-x^2/16>2x$ throughout $|u-p|<\tau<x^2/16$.
The $u,\tau$ integrations are therefore unrestricted within this
last region.

The change of variables $\tau=x^2 a$, $u=p+x^2 b$ gives
\[
  \int \Phi_p(x^2-16\tau)_+^D\,du\,d\tau
   =c\,x^{6D+4},\qquad
  c=\int_{|b|<a<1/16}(a^2-b^2)^D(1-16a)^D\,db\,da\in\Q_{>0}.
\]
Combining this with $x^{3l}$ and the plateau powers gives $c x^M$
with
\[
         M=3l+6D+4+Dl+2D|\mathcal Q|+D+4D|\mathcal E|.
\]
In particular this exponent is independent of the indices and $N$.

Write $\mathrm B$ for the beta integral. For the remaining factors
first integrate in $v$ on \eqref{eq:small}, obtaining
\[
     (t^2-4x)^D x^D\mathrm B(D+1,D+1)(1+t^2-2Xt)^{2D+1}.
\]
The integral of $x^{M+D}(t^2-4x)^D$ over $0<x<t^2/4$ equals
\[
             4^{-M-D-1}\mathrm B(M+D+1,D+1)t^{2M+4D+2}.
\]
Set $R_*=2M+4D+3$, $b=2D+1$. The identity
$1+t^2-2Xt=(1-Ht)(1-t/H)$ and substitution $q=Ht$ now give the
contribution of this tuple as
\begin{equation}\label{eq:tuple}
   c_*H^{-R_*}\int_0^1 q^{R_*-1}(1-q)^b(1-H^{-2}q)^b\,dq
                        =\sum_{j=0}^b k_j H^{-R_*-2j},
\end{equation}
where $c_*>0$ is the rational product of the preceding constants
and $k_j=c_*(-1)^j\binom bj\mathrm B(R_*+j,b+1)$. This contribution
is positive and bounded above and below by positive fixed multiples
of $H^{-R_*}$.

\begin{prop}\label{pr:sums}
If $N\notin S$ then $I(1/N)=0$. For $N\in S$,
\begin{equation}\label{eq:series}
 I(1/N)=\sum_{n\in\mathcal S} b_n(N)
            \sum_{j=0}^b\frac{k_j}{2A_{r_N d_n(R_*+2j)}-2}.
\end{equation}
Each inner sum is rational and strictly positive.
\end{prop}
\begin{proof}
There are no surviving samples for $N\notin S$. For a member,
Lemma~\ref{lem:multiplicity} gives $H=\lambda^{m r_N d_n}$
with multiplicity $m$ for each fixed outer tuple. At
$z=\lambda^{-a}$ the geometric series identity
\[
             \sum_{m\ge1}m z^m=\frac{z}{(1-z)^2}
                              =\frac{1}{2A_a-2}
\]
turns \eqref{eq:tuple} into \eqref{eq:series}. The integral in
\eqref{eq:tuple} proves strict positivity despite the alternating
coefficients. Absolute convergence follows from
$d_n\asymp n\lambda^n$ and \eqref{eq:counts}.
\end{proof}

\subsection{Simultaneous approximations}

Fix finitely many distinct $N\in S$, write $u$ for the vector of
the corresponding values $I(1/N)$ and let $u_T$ be the vector of
partial sums of \eqref{eq:series} through $n=T$. There is a common
denominator for $u_T$ at most $\exp(C'd_T)$. Indeed, multiply
the fixed denominators of the $k_j$ and the integer denominators
in \eqref{eq:series}, and use $\sum_{n\le T}d_n=O(d_T)$.
The vectors are bounded, so the same exponential bound, with an
adjusted constant, holds for the numerators.

Choose $T$ tending to infinity just before omitted intervals of
length tending to infinity, as in Lemma~\ref{lem:gaps}. Let
$n_*$ be the first member of $\mathcal S$ greater than $T$.
Then $d_{n_*}/d_T\to\infty$ and for each coordinate
\begin{equation}\label{eq:tail}
       u_N-u_{T,N}\asymp_N
          b_{n_*}(N)\lambda^{-R_*r_Nd_{n_*}}>0
                     \qquad\text{for all large }T.
\end{equation}
Indeed the sum over $m$ of the positive tuple contributions is
comparable to its first exponential by \eqref{eq:tuple}. The
first retained outer term eventually has $b_{n_*}(N)\ge1$.
The remaining terms are smaller by a factor tending to zero,
since $d_{n+1}/d_n$ is bounded away from one and
$b_n(N)\le e^{Cn}$.

\begin{prop}\label{pr:Liouville}
The values $I(1/N)$ for $N\in S$ are Liouville. For the choice
\eqref{eq:complete} they are algebraically independent, and every
nonconstant rational function over $\Q$ in a finite subfamily is
Liouville.
\end{prop}
\begin{proof}
Each tail in \eqref{eq:tail} is smaller than $\exp(-C''d_T)$
for every fixed $C''>0$ and all sufficiently large selected $T$.
A distinct rational approximation of denominator $q$ to a rational
of fixed denominator $b'$ has error at least $1/(b'q)$.
The positive tails and the denominator bound contradict rationality.
The reduced denominators must then be unbounded, and the same
bounds prove the Liouville property.

For \eqref{eq:complete} order the coordinates by increasing
$r_N=7^e$. For any two in this order the later tail divided by
the earlier tends to zero by \eqref{eq:tail}, since
$\log b_{n_*}(N)=O(n_*)$ and $d_{n_*}/n_*\to\infty$.
Suppose a nonzero polynomial over $\Q$ vanishes at $u$ and take
one of least total degree, say $P$. For every variable on which
it depends, $\partial_iP(u)\ne0$ by minimality in characteristic
zero. With $i$ the first such variable, Taylor expansion on the
active coordinates gives
\[
           P(u_T)=-\partial_iP(u)(u_i-u_{T,i})+o(u_i-u_{T,i}).
\]
For large $T$ this is nonzero and smaller in absolute value than
$\exp(-C''d_T)$ for every fixed $C''>0$. Evaluating a fixed
polynomial on $u_T$ gives a rational of denominator at most
$\exp(O(d_T))$, a contradiction.

For a nonconstant rational function $f$ the nonzero partial
derivatives as rational functions remain nonzero at $u$ by
independence. The denominator of $f$ stays away from zero in
a neighborhood of $u$. The same expansion for $f(u_T)-f(u)$
gives nonzero errors of the same quality. The numerator and
denominator bounds on $u_T$ give denominators $\exp(O(d_T))$
for $f(u_T)$. Since $f(u)$ is transcendental by independence,
these approximations prove the assertion.
\end{proof}

\section{Averaging the cubic and recovering its samples}\label{sec:shifts}

To turn \eqref{eq:signal} into one volume we shall need two
different integrals against the same geometric factors. A signed
polynomial must retain the lattice samples. The individual first
and second moments of its inputs must be computable in $\Q[p]$.

Introduce three shifts $s_{ij}\in[0,x]$ for each $i$ and set
$Y_i=y_i+\sum_{j=1}^3s_{ij}$. On $|y_i|\le\sqrt x$ we have
$|Y_i|\le(1+3\sqrt x)\sqrt x<3\sqrt x$. Thus we remain in the
range of \eqref{eq:cubic}. With $r$ the fractional part of $Y/x$
and $Z_0=10$, expansion gives
\begin{equation}\label{eq:average}
 \begin{aligned}
 J_x(Y)={}& Z_0^2x-Z_0x^2-2Z_0Y^2+xY^2+Y^4/x\\
          &{}+x^3\left(\tfrac13-r^2(1-r)^2\right).
 \end{aligned}
\end{equation}
Integration in one free shift covers a whole period of the last
parenthesis, whose mean is $3/10$. The interval has length $x$,
so integration of $Y^4/x$ also gives a polynomial. Hence one free
shift makes the integral of $J_x(Y)$ a rational polynomial in
$x,y$ and the remaining shifts.

For the signed expression we use a different identity. If $f$
is compactly supported within the working interval, then
\begin{equation}\label{eq:endpoint}
 \int_0^x\!\!\int J_x(y+s)\bigl(f(y)-(s-x)f'(y)\bigr)\,dy\,ds
                       =x\int J_x(y)f(y)\,dy .
\end{equation}
After integration by parts in $y$ the multiplier of $f$ is
$\partial_s((s-x)J_x(y+s))$. The endpoint at $s=x$ vanishes,
and the other gives the right side. The argument holds with
the other shifts fixed. Define
\[
      \Psi=\left(\prod_{i=1}^l\prod_{j=1}^3
                   (1-(s_{ij}-x)\partial_{y_i})\right)
                 \left(\prod_{i=1}^l\partial_{y_i}^4\right)\phi .
\]
All operators act on the same test function and $D>7l$.
Their outputs are supported in $|y_i|\le\sqrt x$. Applying
\eqref{eq:endpoint} once per shift and then Lemma~\ref{lem:sample}
gives
\begin{equation}\label{eq:recovery}
          \int \Psi\prod_{i=1}^l V(x,Y_i,z_i)=24^l I(p).
\end{equation}
The integral is over the previous ranges and the additional
intervals $0\le z_i\le10$ and $0\le s_{ij}\le x$, with Lebesgue
measure in all variables. Their closure is a fixed rational
polytope. The factor $x^{3l}$ in \eqref{eq:signal} comes precisely
from \eqref{eq:endpoint}. Boundedness of the differentiated factors
on this compact domain justifies integration down to $x=0$.

\section{Separating the low moments}\label{sec:moments}

We put \eqref{eq:recovery} into a form suitable for constructing
a polytope. All affine functions and polytopes in this section
are rational. A geometric weight is a product, with repetitions,
of functions $V$ of affine arguments and factors
$(a-\ell^2)_+$ with $a,\ell$ affine. The arguments may involve
$p$. In particular an affine positive part is allowed by taking
$\ell=0$.

\begin{prop}\label{pr:normal}
There are a fixed full-dimensional rational polytope $B$, a geometric
weight $W(\xi,p)$ on $B$, a list $\mathbf z(\xi)$ of affine or
concave piecewise affine functions, and a polynomial $P$ over $\Q$
such that
\begin{equation}\label{eq:normal}
                 \int_B W(\xi,p)P(\mathbf z(\xi))\,d\xi
                          =Q_0(p)I(p).
\end{equation}
Here $Q_0\in\Q[p]$ is positive on $[0,1]$. The mass of $W$ is
positive on this interval, and each of
\[
                    \int_B W,\qquad \int_B W z_i,\qquad
                    \int_B W z_i^2
\]
belongs to $\Q[p]$. Only $W$ depends on $p$ on the left of
\eqref{eq:normal}.
\end{prop}

\subsection{Reducing quadratic positive parts}

Expand the differentiated product of \eqref{eq:recovery}, leaving
$\Phi_p$ untouched. In each summand there is, for every $i$, a
factor $(c_i x-y_i^2)_+^{a_i}$ with $c_i$ a positive rational
square at most one and $a_i\ge D-7l$, by the choice of nodes in
\eqref{eq:cutoff}. Set these support factors aside. The remaining
positive parts, apart from $\Phi_p$ and $V$, are powers of rational
quadratics or affine functions independent of $p$, the shifts and
the surface heights $z_i$ in \eqref{eq:recovery}. Their exponents
are at least $D-7l$. The ordinary polynomial multiplier may involve
the shifts but contains no surface heights.

Write each remaining quadratic as $g=L+\sum_{\nu=1}^r q_\nu$,
where $L$ is affine and $q_\nu$ is a nonzero rational multiple of
a rational linear form squared. Diagonalization over $\Q$ gives
$r\le l+6$ since only $x,y,t,v,u,\tau$ occur. For $a\ge D-7l$
put $h=a-2r\ge3$. Then
\begin{equation}\label{eq:simplex}
        g_+^a=\frac{a!}{h!}
         \int\left(L+\sum_{\nu=1}^r t_\nu\right)_+^h
                     \prod_{\nu=1}^r(q_\nu-t_\nu)_+\,d\mathbf t .
\end{equation}
Indeed $w_\nu=q_\nu-t_\nu$ reduces the integral for $g>0$ to
the simplex $\sum_\nu w_\nu\le g$, $w_\nu\ge0$, with integrand
$(g-\sum_\nu w_\nu)^h\prod_\nu w_\nu$.
The integral is zero for $g\le0$. Use a fresh box for each
occurrence, with rational endpoints strictly enclosing the ranges
of all $q_\nu$ and the full possible support. Such bounds exist
since the original domain and the simplex budgets are bounded.

When the coefficient of the square in $q_\nu$ is positive use
\[
       (q_\nu-t_\nu)_+=(q_\nu-t_\nu)+(t_\nu-q_\nu)_+.
\]
For a negative coefficient leave the original factor unchanged.
Expand on the fixed box just chosen. After division by a positive
rational each retained positive part is affine minus a square,
taken to its positive part. Its threshold $t_\nu=q_\nu$ lies in
the interior of its own interval. Integrating this factor against
any polynomial in $t_\nu$ therefore gives a polynomial in the
original variables. The other term from the displayed identity
is already polynomial. In particular no square involves a shift.

\subsection{Splitting affine positive parts}

For each remaining affine factor $L_+^h$ with $h\ge3$ introduce
a fresh variable $r\in[-B',B']$, where the rational number $B'$
strictly exceeds the maximum of $|L|$ on its box. We have
\begin{equation}\label{eq:hinge}
                L_+^h=h(h-1)\int_{-B'}^{B'}
                                (L-r)_+^{h-2}r_+\,dr .
\end{equation}
For $L>0$ the integration is over $0<r<L$ and otherwise the
integrand vanishes. Regard the two bases of the powers as the
negatives of two separate concave piecewise affine functions
\[
                    z_1=\min(0,r-L),\qquad z_2=\min(0,-r).
\]
For $j=1,2$ their individual moments are
\begin{equation}\label{eq:separate}
 \int_{-B'}^{B'} z_1^j\,dr=\frac{(-1)^j(L+B')^{j+1}}{j+1},
 \qquad
 \int_{-B'}^{B'} z_2^j\,dr=\frac{(-1)^j(B')^{j+1}}{j+1}.
\end{equation}
The joint product in \eqref{eq:hinge} retains the cutoff although
each of these separate integrals is polynomial.

Using a finite index $\sigma$ for the expanded summands, we obtain
\begin{equation}\label{eq:sum}
         24^l I(p)=\sum_\sigma\int_{B_\sigma}
                   W_\sigma(\xi,p)P_\sigma(\mathbf z(\xi))\,d\xi .
\end{equation}
The polytopes $B_\sigma$ consist of the original intervals, including
$0\le s_{ij}\le x$ and $0\le z_i\le10$, and the boxes and intervals
of \eqref{eq:simplex}--\eqref{eq:hinge}. In $\mathbf z$ include the
ordinary coordinates occurring in the polynomial multipliers and
the two concave functions from each occurrence of \eqref{eq:hinge}.
Use individual coordinates for the shifts. The surface heights
$z_i$ in the arguments of $V$ are \emph{excluded} from this list.
The weights consist of the shifted surface factors, the support
factors, $\Phi_p$, and the retained oriented square factors of
\eqref{eq:simplex}. All scalar coefficients can be absorbed into
$P_\sigma$. Only the weights involve $p$.

\subsection{Computing the separate moments}

\begin{lem}\label{lem:moments}
For every $\sigma$, the mass $c_\sigma(p)=\int_{B_\sigma}W_\sigma$
is in $\Q[p]$ and positive on $[0,1]$. The corresponding
integrals against any one input to $P_\sigma$, or its square,
are rational polynomials in $p$.
\end{lem}
\begin{proof}
For an individual concave input integrate its extra variable
using \eqref{eq:separate}. The affine arguments there involve
neither shifts nor surface heights. Integrate all coordinates
introduced in \eqref{eq:simplex}. Each remaining positive part
in these coordinates has its own integration interval and an
interior polynomial threshold. These integrations consequently
leave rational polynomial multipliers.

For $0\le p,\tau\le1$ the interval $[p-\tau,p+\tau]$ is contained
in $[-2,3]$. On it $\Phi_p=(\tau^2-(u-p)^2)^D$ and outside it
$\Phi_p$ vanishes. Integrate first in $u$ and then in $\tau,t,v$.
These integrations are polynomial. At this stage no multiplier
contains a surface height. The only possible dependence of a
multiplier on the shifts is through one individual shift or its
square when that coordinate is the chosen input.

Integrating the surface heights gives $J_x(Y_i)$ for each $i$.
In every triple of shifts at least one shift is absent from the
multiplier. Integrate it first using \eqref{eq:average}. This
leaves a polynomial, and so does integration of the other shifts
on $[0,x]$. The formula applies on the whole required range
because $y_i^2\le c_i x\le x$ on the support.

The remaining $y_i$ integrations have endpoints
$\pm\sqrt{c_i x}$ and polynomial integrands there. Since each
$\sqrt{c_i}$ is rational, only nonnegative integral powers of
$\sqrt x$ occur, with coefficients in $\Q[p]$. Each such power
has rational integral on $[0,1/4]$. This proves the assertions
on moments.

For positivity of the mass choose $x$ small and positive,
$y_i$ near zero, shifts in the interiors of their intervals,
surface heights near nine and $u$ near $p$ with $\tau>0$.
Every retained square factor has its own interval crossing its
threshold. The functions from \eqref{eq:hinge} occur only in the
polynomial. These choices make $W_\sigma$ positive on an open
set for every $p$, including the two endpoints.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:normal}]
Use independent copies of all $B_\sigma$ and the product of their
weights. Multiplying $P_\sigma$ by $c_\sigma(p)$ before summation
would give $24^l I(p)\prod_\sigma c_\sigma(p)$ on integration.
To make those polynomial coefficients independent of $p$, put
$d_0=\max_\sigma\deg c_\sigma$ and add coordinates
$v_1,\ldots,v_{d_0}\in[-1,1]$ with product weight
\[
                             \prod_{i=1}^{d_0}(2+v_i+p).
\]
For one coordinate integration of $1$ gives $4+2p$ and integration
of $v_i$ gives $2/3$. Thus integration of square-free monomials
produces all the polynomials $(4+2p)^j(2/3)^{d_0-j}$,
$0\le j\le d_0$. They span $\Q[p]_{\le d_0}$. Choose rational
polynomials $L_\sigma(v)$ integrating to $c_\sigma(p)$ in this
weight. When $d_0=0$ use constants.

Take $B$ to be the product domain, $W$ the full product weight,
and $P=\sum_\sigma L_\sigma P_\sigma$. This gives
\eqref{eq:normal} with $Q_0=24^l\prod_\sigma c_\sigma$.
The new factors are nonnegative affine functions on their domain.
Include the new coordinates as individual inputs. Their moments
and the earlier ones have the required property by product
integration and Lemma~\ref{lem:moments}.
\end{proof}

\section{One polytope for the entire family}\label{sec:polytope}

\begin{lem}\label{lem:concave}
Let $P$ be any rational polynomial on a compact rational box in
$\R^a$. There are a product $\Delta$ of ordered simplices with
uniform probability measure, a rational concave piecewise affine
function $H(\mathbf z,r)$ on the product of the box and $\Delta$,
and positive rational constants $C_0,L_0,R_1$ such that
\begin{equation}\label{eq:expect}
             \mathbb E_r H(\mathbf z,r)=P(\mathbf z)+
                       C_0+L_0\sum_i z_i-R_1\sum_i z_i^2.
\end{equation}
Each affine piece in a minimum representation of $H$ is
nondecreasing in each $z_i$. Both $H$ and the last three terms
together on the right are at least one.
\end{lem}
\begin{proof}
By polarization of monomials, $P$ is a sum of univariate rational
polynomials $h_j(d_j\cdot\mathbf z)$ in rational directions.
For each direction choose a rational interval containing its
range in the interior and a rational $\kappa_j>0$ so large that
$h_j(t)-\kappa_jt^2$ has strictly negative second derivative on
the interval. Choose an integer $R_1>0$ making
\[
                      R_1\mathrm{Id}-\sum_j\kappa_jd_jd_j^t
\]
positive definite. Rational symmetric elimination decomposes this
matrix into a sum of $b_i w_iw_i^t$ with positive rational $b_i$
and rational vectors $w_i$. Append the functions $-b_i t^2$ in
these directions. We have now written
\[
                  P(\mathbf z)-R_1\sum_i z_i^2
                              =\sum_j q_j(d_j\cdot\mathbf z)
\]
with $q_j''<0$ on the chosen intervals. The diagonal correction
uses only the separate moments of Proposition~\ref{pr:normal}.

Consider one $q$ on $[A,B']$ and set $L=B'-A$. Twice integrating
the second derivative gives
\[
 q(t)=q(A)+q'(B')(t-A)
              +\int_A^{B'}\min(t-A,u-A)(-q''(u))\,du .
\]
Represent $-q''(A+Ls)$ in the degree-$n$ Bernstein basis with
positive rational coefficients $\beta_j$. To see this, the degree-$n$
coefficients of $s^k$ are $\binom jk/\binom nk$, converging uniformly
in $j$ to $(j/n)^k$ for fixed $k$. Strict positivity on the compact
interval gives the desired representation for large $n$.

Under uniform probability on the ordered simplex
$0\le r_1\le\cdots\le r_{n+1}\le1$, the density of $r_{j+1}$
is $(n+1)\binom nj s^j(1-s)^{n-j}$ by slicing. Therefore
\begin{equation}\label{eq:bern}
  q(A)+q'(B')(t-A)+\frac{L}{n+1}
                  \sum_{j=0}^{n}\beta_j\min(t-A,Lr_{j+1})
\end{equation}
has expectation exactly $q(t)$. It is jointly concave and
piecewise affine in $t,r$ with rational pieces.

Take independent simplices for the different summands. Their
sum of functions \eqref{eq:bern} is a minimum of finitely many
rational affine functions of $\mathbf z,r$. Add $L_0\sum_i z_i$
with $L_0$ large enough that every affine piece has nonnegative
slope in every $z_i$. Add $C_0$ large enough for the two lower
bounds on the compact domains. This proves \eqref{eq:expect}.
\end{proof}

Apply the lemma on a rational box containing the ranges of all
the inputs in \eqref{eq:normal}. Substitution of $\mathbf z(\xi)$
preserves concavity and piecewise affinity. Indeed every affine
piece becomes a nonnegative linear combination of the concave
inputs plus an affine function of $r$, and taking the minimum
preserves concavity. Let $\nu>0$ be the rational Euclidean volume
of $\Delta$. Thus
\[
       \Pi=\{(\xi,r,h):\xi\in B,\ r\in\Delta,\quad
                           0\le h\le H(\mathbf z(\xi),r)/\nu\}
\]
is a fixed full-dimensional rational polytope independent of $p$.
Extend $W$ to it by ignoring the new variables. Integration first
in $h$ and then in $r$ gives
\begin{equation}\label{eq:polytope}
                \int_\Pi W(\xi,p)\,d\xi\,dr\,dh
                         =R_0(p)+Q_0(p)I(p).
\end{equation}
Here $R_0$ is the integral against $W$ on $B$ of
$C_0+L_0\sum_i z_i-R_1\sum_i z_i^2$. By
Proposition~\ref{pr:normal} it belongs to $\Q[p]$ and is strictly
positive on $[0,1]$. The absence of mixed quadratic terms in the
correction is what makes this deduction possible.

\section{Geometric realization of the weight}\label{sec:geometry}

We now use $\xi$ for the entire coordinate on $\Pi$, including
the new variables, and write $d=\dim\Pi$. The surface $T$ realizes
each factor $V$ by Proposition~\ref{pr:uniform}. To realize a
factor $(a-\ell^2)_+$, we require a second rational surface.

\subsection{A rational quotient of an elliptic product}

Let $E:y^2=x^3-x$ over $\Q$, with origin $O_E$ at infinity.
Assign line bundles $L(M)$ additively to symmetric integral
two-by-two matrices $M$ on $E^2$. For the diagonal basis use the
pullbacks of $O_E$ by the coordinate projections. For the
off-diagonal basis use the pullback of $O_E$ by addition minus
the two coordinate divisors. With the area form on $E(\C)$
normalized to have integral one, the invariant forms of these
three classes have the three indicated Hermitian matrices. Thus
\[
             c_1(L(M))^2/2=\det M,\qquad
                    \deg(w^*L(M))=w^t M w
\]
for an integral column $w$ defining a homomorphism $E\to E^2$.

For $M$ positive definite, ampleness, Kodaira vanishing and
Riemann--Roch give $h^0(L(M))=\det M$. If $M$ has a negative
direction, choose an integral vector $w$ with $w^t M w<0$.
A translate of its image avoiding containment in a putative
effective divisor contradicts the negative degree. For singular
positive semidefinite $M$, multiplication by a nonzero section of
$L(\mathrm{Id})$ gives the upper bound $\det(M+\mathrm{Id})$.

Let $\mu_4$ act diagonally on the two factors by
$(x_i,y_i)\mapsto(\zeta^2 x_i,\zeta y_i)$. Let
$\pi:E^2\to T_0$ be the finite quotient. It is normal and
projective over $\Q$, using the invariant sections of a linearized
product polarization. The invariant functions $t=x_2/x_1$ and
$w=y_2/y_1$ satisfy
\begin{equation}\label{eq:quotient}
                         x_1^2=\frac{w^2-t}{w^2-t^3}.
\end{equation}
Adjoining $x_1,y_1$ recovers the entire function field in degree
at most four. After extension to $\C$ the four automorphisms
fixing $t,w$ give the reverse bound. Thus $t,w$ generate the
invariant field over $\Q$ and $T_0$ is $\Q$-rational.

The coordinate and addition divisors above are invariant, and
the action is free away from finitely many points. For each such
divisor $D$ the identity $\pi^*\pi_*D=4D$ holds in codimension one
by summing the four translates. The pushforward is Cartier.
Indeed the line bundle of $D$ is trivial over the semilocal ring
at a finite fiber. Choose a single local equation on a neighborhood
of this fiber and shrink downstairs so the whole inverse image
is contained in that neighborhood. The field norm of the equation
is a local equation for the pushforward by the valuation formula
for norms on normal varieties. This gives line bundles $\bar L(M)$
on $T_0$ with $\pi^*\bar L(M)=L(4M)$.

Let $T_1\to T_0$ be a fixed smooth projective resolution over
$\Q$ \cite{bm} and denote the pullbacks by $L_1(M)$. Normality
and the projection formula preserve their sections.

\begin{lem}\label{lem:parabola}
For integral $M$ with entries $O(m)$ one has uniformly
\begin{equation}\label{eq:para}
              h^0(T_1,L_1(M))=4\,\1_{\{M>0\}}\det M+O(m+1),
\end{equation}
where $M>0$ denotes positive definiteness.
\end{lem}
\begin{proof}
The sheaf $\pi_*\OO_{E^2}$ is torsion free of rank four. For a
sufficiently positive very ample divisor $H$ there are injections
\[
                   \OO_{T_0}(-H)^4\hookrightarrow\pi_*\OO_{E^2}
                                    \hookrightarrow\OO_{T_0}(H)^4.
\]
Use generically independent sections of the twisted sheaf and
of its twisted dual. After tensoring by $\bar L(M)$, the section
counts of the two outer terms differ from $4h^0(\bar L(M))$ by
$O(m+1)$. Indeed restrict to a fixed general smooth integral curve
in $|H|$ avoiding the finite singular locus, after base change to
$\C$. The restriction degrees are $O(m+1)$ in absolute value,
so the bounds follow from the divisor restriction sequences.
The middle count is $h^0(E^2,L(4M))$. Its leading term for
positive definite $M$ is $16\det M$, and the singular semidefinite
bound $\det(4M+\mathrm{Id})$ is $O(m+1)$ in that case of rank
at most one. The negative-direction case has no sections.
\end{proof}

\subsection{Products of the two surfaces}

Let $j$ be the number of factors $V$ in $W$ and $b$ the number
of factors $(a-\ell^2)_+$, including repetitions. Take the
$\Q$-rational variety $Y=T^j\times T_1^b$ and form rational affine
divisor data
\begin{equation}\label{eq:data}
                B(\xi,p)=B_0(p)+\sum_{i=1}^d \xi_i B_i
\end{equation}
by exterior products, written additively. Each $V$ uses the
corresponding $xO+yv+zF$ on its own copy of $T$. Each other
factor uses on its own copy of $T_1$ the matrix
\[
              \begin{pmatrix}1&\ell(\xi,p)\\
                              \ell(\xi,p)&a(\xi,p)\end{pmatrix}.
\]
Its determinant is $a-\ell^2$ and positivity is precisely
$a-\ell^2>0$. We use fixed Cartier representatives for the
generators in \eqref{eq:data}. The $B_i$ are independent of $p$,
and $B_0(p)$ is affine in $p$.

For any positive integer $q$ for which $qB(\xi,p)$ is integral
in these generators, the product formula for sections,
\eqref{eq:surface} and \eqref{eq:para} give
\begin{equation}\label{eq:base}
              h^0(Y,qB(\xi,p))=q^{2(j+b)}2^{-j}4^b W(\xi,p)
                                      + O(q^{2(j+b)-1}).
\end{equation}
This estimate is uniform on $\Pi\times[0,1]$. In particular all
summands near the accumulation of slopes are covered.

\section{The complete linear series and the integer branch}\label{sec:finish}

\subsection{A fixed toric bundle}

Choose $c\in\Z_{>0}$ clearing the denominators of the coefficients
of $B_i$ and of both coefficients of $B_0(p)$. Choose $b_0>0$
integral so that $b_0\Pi$ is a lattice polytope with the integer
decomposition property. For completeness, take a lattice dilation
$K_0$ of $\Pi$ and use $dK_0$. A lattice point of $mdK_0$ is a
nonnegative combination of at most $d+1$ vertices with coefficients
summing to $md$. Taking floors leaves a lattice point at integral
level $j'$ with $0\le j'\le d$. Combine it with $d-j'$ whole
vertices and partition the remaining vertices, with multiplicity,
into groups of $d$. This expresses the original point as a sum of
$m$ lattice points of $dK_0$.

Form $X_0=\Proj_Y\Rho$ from the graded algebra
\begin{equation}\label{eq:algebra}
     \Rho_m=\bigoplus_{u\in mb_0\Pi\cap\Z^d}
                        \OO_Y\left(c\sum_{i=1}^d u_i B_i\right),
                          \qquad m\ge0 ,
\end{equation}
with multiplication by addition of lattice indices. Over simultaneous
trivializations of the finitely many bundles it is the semigroup
algebra of the cone over $b_0\Pi$. This semigroup is saturated
since it consists of all lattice points of the cone. It is generated
in degree one by the integer decomposition property. Hence $X_0$
is normal, projective and geometrically integral, with invertible
tautological sheaf. On a dense trivializing open the fiber is a
toric variety with a split dense torus of dimension $d$. This
proves $\Q$-rationality of $X_0$.

Let $\pi_0:X_0\to Y$ be the projection and take a smooth projective
resolution $X\to X_0$ over $\Q$ \cite{bm}. Use on $X$ the pullback
of the affine divisor data
\begin{equation}\label{eq:bundle}
              M(p)=\OO_{X_0}(1)+\pi_0^*(cb_0 B_0(p)),
\end{equation}
writing $M(p)=A_0+pB_0'$ on $X$. Both coefficients are integral
Cartier classes defined over $\Q$. They admit Cartier divisor
representatives over $\Q$ by choosing rational sections at the
generic point.

\begin{prop}\label{pr:full}
Put $n=d+2(j+b)=\dim X$. Then for $0\le p\le1$,
\begin{equation}\label{eq:volume}
          \vol_X(M(p))=K_0'\int_\Pi W(\xi,p)\,d\xi,\qquad
          K_0'=n!\,b_0^d(cb_0)^{2(j+b)}2^{-j}4^b .
\end{equation}
\end{prop}
\begin{proof}
First take $p$ rational and $m$ sufficiently divisible. Normality
of $X_0$ and the projection formula preserve sections upon
resolution. Over a finite affine cover of $Y$, generation in
degree one and the high-degree comparison for $\Proj$
\cite[Lemma~30.14.3]{stacks} give the natural isomorphism
$\Rho_m\simeq(\pi_0)_*\OO_{X_0}(m)$ for all large $m$.
These local isomorphisms agree on overlaps. Twisting by the base
bundle therefore gives the \emph{entire} space
\begin{equation}\label{eq:full}
 H^0(X,mM(p))=
 \bigoplus_{u\in mb_0\Pi\cap\Z^d}
              H^0\!\left(Y,qB\bigl(u/(mb_0),p\bigr)\right),
                          \qquad q=mcb_0 .
\end{equation}

There are $O(m^d)$ lattice points, so the sum of the errors in
\eqref{eq:base} is $O(m^{n-1})$. The leading terms give the
Riemann sum of the continuous weight on the fixed polytope with
mesh $1/(mb_0)$. Multiplying by $n!/m^n$ gives \eqref{eq:volume}.
This computes the limit for rational classes by homogeneous
scaling. Both sides are continuous in $p$, by continuity of volume
\cite[\S2.2.C]{laz} and compactness of the integration domain.
Thus the identity holds throughout the interval.
\end{proof}

\subsection{One rescaling for all integer inputs}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:ind}]
Combining \eqref{eq:polytope} and \eqref{eq:volume} gives
\eqref{eq:master} with $R=K_0'R_0$ and $Q=K_0'Q_0$. Each class
$M(p)$ is big since the weight is positive on an open set and the
height is strictly positive. In particular
\[
      \vol_X(NA_0+B_0')=N^n\bigl(R(1/N)+Q(1/N)I(1/N)\bigr).
\]

Take $k\ge1$ with $n+k\ge\deg R$. Pass to the single variety
$X'=X\times\PP^k$ with projections $\pi_1,\pi_2$. Choose an
integer $c'>0$ clearing every coefficient denominator of $R$.
With $H$ a hyperplane on $\PP^k$ put
\[
          A=c'(\pi_1^*A_0+\pi_2^*H),\qquad B=c'\pi_1^* B_0' .
\]
Let $d'=n+k$ and $b'=(c')^{d'}\binom{d'}{k}$. The product
formula for sections, or the corresponding volume formula, gives
\begin{equation}\label{eq:final}
 \begin{aligned}
       v_N&=\vol_{X'}(NA+B)
            =P(N)+b'N^{d'}Q(1/N)I(1/N),\\
       P(N)&=b'N^{d'}R(1/N)\in\Z[N].
 \end{aligned}
\end{equation}
The degree choice makes every exponent in $P$ nonnegative and the
one rescaling clears all denominators. The variety $X'$ is smooth,
projective and rational over $\Q$. Both integral divisors $A,B$ on this variety are fixed as $N$ varies.

Both $P(N)$ and the rational coefficient of $I(1/N)$ are positive.
For $N\notin S$ the series term vanishes. For $N\in S$ it is
positive and Liouville by Propositions~\ref{pr:sums} and
\ref{pr:Liouville}. A rational affine change with nonzero slope
preserves the Liouville property, since it multiplies approximation
errors by a fixed constant and increases denominators by at most
a fixed factor. This proves Theorem~\ref{th:main}.

For the choice \eqref{eq:complete}, any finite list of member
volumes is obtained by an invertible diagonal rational affine
change from the corresponding values $I(1/N)$. Applying
Proposition~\ref{pr:Liouville} also to the composite rational
functions proves Theorem~\ref{th:ind}.
\end{proof}

\section{Approximation and decision}\label{sec:computability}

\begin{proof}[Proof of Corollary~\ref{cor:decision}]
For \eqref{eq:complete} the integrality, rationality and algebraicity
sets are all $\Z_{>0}\setminus S$ by \eqref{eq:main} and Liouville's
theorem. Membership in each is therefore co-computably enumerable
complete.

For approximation in the general construction set $r_N=1$. In the
complete example, first check by increasing $e$ whether $N=U_{7^e}$
for some positive $e$. If it is not of this form use $I(1/N)=0$.
Otherwise put $r_N=7^e$ without testing whether $e\in K$. The
counts $b_n(N)$ in \eqref{eq:series} are obtained by finite
enumeration in the bounded boxes. The formula works also on
nonmembers with these choices, since every count then vanishes.

For an effective bound let $a$ be the fixed number of bounded
witness coordinates, including intermediate values and the input.
Then $b_n(N)\le(12U_n+1)^2(2U_n+1)^a$. For $j\ge1$ we have
\[
  2A_j-2=\lambda^j(1-\lambda^{-j})^2\ge\lambda^j/2,\qquad
  U_n<6^n,\qquad d_n\ge n(5^n/2-1).
\]
Thus with $C=2\sum_j|k_j|$ the absolute contribution at $n$ is
bounded by
\[
         C(12\cdot6^n+1)^2(2\cdot6^n+1)^a
                      5^{-R_* n(5^n-3)/2}.
\]
The ratio of successive bounds is at most
$6^{a+2}5^{-R_*(4n+5)5^n/2+3R_*/2}$, decreasing to zero.
Beyond a computable index it is below $1/2$. This gives an
effective geometric tail. The rational data in \eqref{eq:final}
are fixed, so absolute errors can be made arbitrarily small
uniformly in $N$.
\end{proof}

In the complete example no computable positive function of $N$
can bound $v_N-P(N)$ below whenever this difference is positive.
Such a bound, combined with the approximation algorithm, would
decide membership in $S$.

For example, let $K$ in \eqref{eq:complete} be the halting set for
a fixed effective enumeration of programs. Given a program index
$e\ge1$, compute $N=U_{7^e}$ by the Pell recurrence.
On the fixed variety of Theorem~\ref{th:ind} the corresponding
volume is a positive integer if the program runs forever and is
Liouville if it halts. The index $N$ is computed without waiting
for the program to run.

The question whether every volume of a line bundle on a smooth
projective variety is a period was raised in \cite[p.~2637]{ow}.
An affirmative answer would make all the member values in
Theorem~\ref{th:ind} periods. The Liouville property by itself
does not settle that question.

\end{document}